\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathrsfs,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=15.65cm,textheight=24.45cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,array,booktabs,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={The weak endpoint of the bilinear ball multiplier},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},pdfsubject={Mathematics},pdfkeywords={Bilinear ball multiplier, weak type, time-frequency analysis, transference}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\title[Weak endpoint of the ball multiplier]{The weak endpoint of the bilinear ball multiplier}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}
\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}

\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\dd}{\,\mathrm d}

\newcommand{\E}{\mathbb E}

\newcommand{\TT}{\mathbb T}

\begin{document}
\begin{abstract}
We resolve the weak \((2,2,1)\) endpoint for the bilinear ball multiplier: the bound holds in dimension one and fails in every higher dimension, even on diagonal characteristic functions. The higher-dimensional periodic and thin-transition restricted weak constants grow at least as \(\log\log R\) and \(\log\log(1/\tau)\), respectively.
\end{abstract}
\maketitle

\section{Introduction}
For \(R>0\) put
\[
 B_R(f,g)(x)=\iint_{|\xi|^2+|\eta|^2<R^2}
 \widehat f(\xi)\widehat g(\eta)e^{2\pi i x\cdot(\xi+\eta)}
 \dd\xi\dd\eta,\qquad
 \norm{u}_{1,\infty}=\sup_{s>0}s|\{|u|>s\}|.
\]
Our Fourier transform uses \(e^{-2\pi i x\cdot\xi}\). The integral is defined pointwise for \(L^2\) inputs, by Cauchy--Schwarz on bounded frequency sets. Let \(S_R\) be the corresponding Fourier series operator on \(\TT^n=\R^n/\Z^n\), with normalized Haar measure:
\[
 S_R(F,G)(x)=\sum_{|k|^2+|\ell|^2<R^2}
 \widehat F(k)\widehat G(\ell)e^{2\pi i (k+\ell)\cdot x}.
\]
Grafakos and Li \cite{GL} established the complete strong-type classification, in particular the positive one-dimensional result for finite input exponents and output exponent \(p>1\), and the failure of strong type in higher dimensions. In Theorem 1.5 they showed numerous failures of restricted weak type, leaving \((p_1,p_2,p)=(2,2,1)\) undecided in all dimensions; see the explicit statement immediately following its proof description on p.~5 of their preprint. Their Theorem 1.6 gives logarithmic growth for the strong \(L^2\times L^2\to L^1\) constants of spherical partial sums, which by itself implies no failure of the weak endpoint. We resolve the weak endpoint in all dimensions.

\begin{theorem}\label{main}
In dimension \(n=1\),
\[
 \norm{B_R(f,g)}_{1,\infty}\le C\norm f_2\norm g_2,\qquad
 \norm{S_R(F,G)}_{1,\infty}\le C\norm F_2\norm G_2
\]
with an absolute constant independent of \(R\). For every \(n\ge2\) and every fixed \(R>0\),
\[
 \sup_{0<|E|<\infty}\frac{\norm{B_R(1_E,1_E)}_{1,\infty}}{|E|}=\infty.
\]
Moreover, on \(\TT^n\), for every sufficiently large real \(R\),
\[
 \sup_{|E|>0}\frac{\norm{S_R(1_E,1_E)}_{1,\infty}}{|E|}
 \ge c_n\log\log R .
\]
\end{theorem}

\begin{theorem}\label{extensions}
Let \(\mu\) be a finite complex Borel measure on
\(\R^2\times(0,\infty)\). In dimension one the symbol
\[
 m(\xi,\eta)=\int 1_{\{(\xi-a)^2+(\eta-b)^2<r^2\}}\dd\mu(a,b,r)
\]
satisfies \(\norm{T_m(f,g)}_{1,\infty}\le C\norm\mu_{\rm TV}\norm f_2\norm g_2\).
In dimension \(n\ge2\), let \(M\ge1\), \(0<\tau<1/2\), and suppose
\[
 |a_\tau|\le M,\quad
 a_\tau(\xi,\eta)=1_{\{Q<1\}}\ \text{if } |1-Q|>M\tau,
 \qquad Q=|\xi|^2+|\eta|^2 .
\]
Then, for sufficiently small \(\tau\),
\[
 \sup_{0<|E|<\infty}
 \frac{\norm{T_{a_\tau}(1_E,1_E)}_{1,\infty}}{|E|}
 \ge c_{n,M}\log\log(1/\tau).
\]
\end{theorem}
The one-dimensional argument builds on the circle decomposition and two-scale tree estimates in \cite[Sections 4, 8--10]{GL}, with direct summation at the boundary exponent. The high-dimensional argument estimates the actual quadratic ball cutoff at finite radius and complements the strip and tangent constructions in \cite[Section 3]{GL}. The thin-transition result addresses the weak endpoint of the quantitative problem in \cite[Theorem 3.6]{GL}.

\medskip\noindent\textbf{Proof overview and organization.}
Sections 2--3 separate neighboring bad intervals from a randomized complement and control the neighboring term using modulated Hilbert kernels and Carleson's theorem. Section 4 establishes an absolute-density estimate for the two-scale model; Section 5 treats the annular smooth pieces and proves the one-dimensional Euclidean bound. Section 6 proves a simultaneous adjoint Carleson inequality and applies it to superpositions of discs. Sections 7--8 construct moving wave packets, estimate the finite-radius curvature error and pass to characteristic functions. Section 9 proves the corresponding periodic and thin-transition results. The double-logarithmic estimates are lower bounds; the other one-dimensional conjugate pairs are outside the classification here.

\section{Spatial separation of the inputs}
By dilation it suffices initially to treat \(B=B_1\) on the line. Fix a measurable set \(E\) of finite positive measure \(A\), and rescale the two nonzero inputs separately so that \(\norm f_2=\norm g_2=\sqrt A\). We will find \(E'\subset E\) of measure at least \(A/2\) with
\begin{equation}\label{major}
 \int_{E'}|B(f,g)|\dd x\le CA.
\end{equation}
Undoing the rescaling makes the right side \(C\norm f_2\norm g_2\); applying this to any finite-measure subset of a superlevel set gives the weak bound.

Write \(M_r u=(M(|u|^r))^{1/r}\) with \(M\) the uncentered Hardy--Littlewood maximal operator. Write \(C_{\rm HL}\ge1\) for its weak \((1,1)\) constant and fix \(K_0=(8C_{\rm HL})^{1/2}\). Put
\[
 \Omega=\{M_2 f>K_0\}\cup\{M_2g>K_0\}.
\]
Applying the weak \((1,1)\) bound to \(|f|^2,|g|^2\) gives
\[
 |\Omega|\le C_{\rm HL}K_0^{-2}(\|f\|_2^2+\|g\|_2^2)=A/4.
\] \begin{lemma}[Spatial separation]\label{spatial}
There exists a neighboring tensor \(L=\sum_I f_I\otimes G_I\) of projective norm at most \(\sqrt3 A\), with local product bounds \(\|f_I\|_2\|G_I\|_2\le CK_0^2|I|\), whose complement is a sum and an expectation of separated pairs satisfying \eqref{separate}.
\end{lemma}
\begin{proof}
The maximal dyadic intervals \(I\) with \(\dist(I,\Omega^c)\ge8|I|\) cover \(\Omega\) up to endpoints: arbitrarily short intervals around each interior point qualify, whereas sufficiently long ones cannot. The parent fails the condition, so
\[
 8|I|\le\dist(x,\Omega^c)\le18|I|\quad(x\in\overline I).
\]
By choosing an interval of length \(O(|I|)\) containing \(I\) and a good point we obtain
\begin{equation}\label{localenergy}
 \norm{f1_I}_2^2+\norm{g1_I}_2^2\le CK_0^2|I|.
\end{equation}
At a common endpoint the ratio of lengths of adjacent intervals lies in \([8/18,18/8]\), hence in \([1/2,2]\) by dyadicity. No sequence of intervals can accumulate at an interior endpoint with lengths tending to zero, since the distance there is positive. Thus each interval has at most two distinct neighbors. Let \(\mathcal N(I)\) be these neighbors together with \(I\) itself; \(f_I=f1_I\), \(g_I=g1_I\), \(G_I=\sum_{J\in\mathcal N(I)}g_J\), \(f_0=f1_{\Omega^c}\), \(g_0=g1_{\Omega^c}\).
The neighboring tensor is \(L=\sum_I f_I\otimes G_I\). The local estimate and finite overlap give
\[
 \norm{f_I}_2\norm{G_I}_2\le CK_0^2|I|,\qquad
 \sum_I\norm{f_I}_2\norm{G_I}_2\le\sqrt3\norm f_2\norm g_2.
\]

For the complementary tensor take independent fair Bernoulli variables \(X_I\), and define
\[
 U=\sum_I2X_I f_I,\qquad
 V=\sum_J 2^{|\mathcal N(J)|}\prod_{I\in\mathcal N(J)}(1-X_I)g_J .
\]
For neighboring \(I,J\) the product coefficient vanishes, and otherwise its expectation is one by independence. Therefore
\begin{equation}\label{randomtensor}
 f\otimes g-L=f_0\otimes g+(f1_\Omega)\otimes g_0+\E(U\otimes V).
\end{equation}
The series converge in \(L^2\) for each input and the expected tensor converges in the projective \(L^2\)-tensor norm, by dominated convergence and the uniform norm bounds. Each pair \((u,v)\) on the right satisfies
\begin{equation}\label{separate}
 \norm u_2+\norm v_2\le C\sqrt A,\qquad
 \min(M_2u(x),M_2v(x))\le C K_0\quad\text{a.e.}
\end{equation}
For the first two pairs use the bounded good factor. For a random pair, \(|U|\le2|f|\), \(|V|\le8|g|\), so both are bounded in this maximal sense at good points. At \(x\in I\), the neighborhood of radius \(|I|/8\) meets at most \(I\) and one adjacent interval, because adjacent intervals have length at least \(|I|/2\). If \(U\) is nonzero in one of those intervals, \(V\) vanishes in both; otherwise \(U\) vanishes in both. For the vanishing input only intervals of length at least \(|I|/8\) containing \(x\) can contribute to its maximal function. Enlarging such an interval to contain a good point costs a bounded factor by the distance estimate above. This proves \eqref{separate}.
\end{proof}
We apply \eqref{randomtensor} inside scalar pairings or before a fixed output projection. We estimate the neighboring term next.

\section{Neighboring frequency-graph pairings}
The disc caps have monotone frequency graphs; we first bound the general graph pairing.
\begin{lemma}[Frequency-graph estimate]\label{graphlemma}
Consider a measurable bounded graph \(\phi:J\to\R\), with \(J\) a bounded interval, and assume
\[
 |\{\eta\in J:\phi(\eta)\in D\}|\le H_\phi|D|
 \quad\text{for each measurable }D\subset\R.
\]
Let \(|a|\le1\) on \(J\), and for \(x\notin\Omega\) set
\[
 T_I(x)=\int_J a(\eta)\widehat G_I(\eta)e^{2\pi i x(\eta+\phi(\eta))}
 \int_I \frac{f_I(y)e^{-2\pi i y\phi(\eta)}}{x-y}\dd y\dd\eta .
\]
Then
\begin{equation}\label{graph}
 \sum_I\left|\int T_I h\right|\le C\sqrt{H_\phi} A
 \quad (|h|\le1,\ \operatorname{supp}h\subset\Omega^c,\ 
              |\operatorname{supp}h|\le A).
\end{equation}
\end{lemma}
\begin{proof}
Put \(d_I(x)=|I|^{-1}\int_I(x-z)^{-1}\dd z\). For \(x\notin\Omega\),
\[
 |(x-y)^{-1}-d_I(x)|\le C|I|/|x-c_I|^2,
\]
where \(c_I\) is the center. The Cauchy--Schwarz inequality in \(\eta\), the graph measure bound and Plancherel's theorem bound the error in \(T_I\) by
\[
 C\sqrt{H_\phi}\norm{G_I}_2\norm{f_I}_2|I|/|x-c_I|^2.
\]
Indeed the inner error is the Fourier transform of
\(f_I(y)((x-y)^{-1}-d_I(x))\) evaluated at \(\phi(\eta)\). Integration on \(\Omega^c\), where \(|x-c_I|\ge8|I|\), costs a constant after multiplication by \(|I|\); summing costs \(C\sqrt{H_\phi} A\).

For the averaged denominator, the Fourier coefficient mass is bounded by
\[
 \int_J |\widehat G_I(\eta)\widehat f_I(\phi(\eta))|\dd\eta
 \le\sqrt{H_\phi}\norm{G_I}_2\norm{f_I}_2\le C\sqrt{H_\phi} K_0^2|I|.
\]
Define the modulated Hilbert maximal function on \(\Omega\) by
\[
 \mathcal Ch(z)=\sup_\theta
 \left|\int h(x)e^{2\pi i\theta x}(x-z)^{-1}\dd x\right|.
\]
Since \(h\) vanishes on the open set \(\Omega\), the integral defining \(\mathcal Ch(z)\) is nonsingular for any \(z\in\Omega\). The Carleson weak \((2,2)\) theorem \cite{LT} gives the needed weak bound: the modulated Hilbert transform equals a modulated half-line projection up to fixed constants and an identity term. One may first take rational modulations, obtain the kernel off the support by Abel regularization, then use continuity in the modulation. Integrating its weak bound over \(\Omega\) gives
\(\int_\Omega\mathcal Ch\le C|\Omega|^{1/2}\norm h_2\), by integrating \(\min(|\Omega|,C\norm h_2^2/s^2)\) in \(s\). Consequently the main terms in \eqref{graph} total at most
\[
 C\sqrt{H_\phi} K_0^2\sum_I\int_I\mathcal Ch(z)\dd z
 \le C\sqrt{H_\phi} A .
\]

\end{proof}
\begin{proposition}[Neighboring disc pairing]\label{neighbor}
For the tensor \(L\) of Lemma \ref{spatial} and the tests of Lemma \ref{graphlemma}, we have \eqref{near}.
\end{proposition}
\begin{proof}
Up to a null set the unit disc decomposes into the inscribed square \([-2^{-1/2},2^{-1/2}]^2\) and four congruent caps. The square uses a product of interval Fourier projections, so Cauchy--Schwarz and the neighboring energy bound control its output in \(L^1\). In the upper cap, integrate the \(\xi\)-variable from \(-\sqrt{1-\eta^2}\) to \(+\sqrt{1-\eta^2}\), for \(2^{-1/2}<\eta<1\). Its kernel outside \(I\) is the difference of the two graphs above divided by \(2\pi i\). Each graph is monotone with \(|\phi'|\ge1\), giving \(H_\phi=1\). The lower cap has the same bounds; the left and right caps interchange the variables and regroup the symmetric neighboring relation. This proves
\begin{equation}\label{near}
 \left|\int h\,B[L]\right|\le CA
\end{equation}
for tests in \eqref{graph}. Fubini is justified by bounded frequency ranges and the distance from \(I\) to \(\Omega^c\); the neighboring sum converges in the projective tensor norm.
\end{proof}

\section{An absolute density estimate for the two-scale model}
For the complementary tensor we need a boundary estimate for the two-scale model of Grafakos and Li \cite[Sections 8--10]{GL}. Their finite two-scale form is
\begin{equation}\label{model}
 \Lambda(F_1,F_2,F_3)=\sum_\nu\sum_{T\in\mathcal S_\nu}
  \int_\R\int_T^{2T}\int_{U_\nu} c_\nu(u,t)
     \prod_{j=1}^3 P_{j,u,t}F_j(x)\dd u\dd t\dd x .
\end{equation}
Here \(\mathcal S_\nu\) consists of consecutive dyadic scales with minimum \(T_{\min}\). Each arc has a dyadic \(0<\beta\le1\), sign \(\sigma=\pm1\),
\[
 \beta_1=1,\quad \beta_2=\beta_3=\beta,\quad
 \gamma_1=u,\quad\gamma_3=-u-\gamma_2,\qquad
 1/2\le\beta\gamma_2'\le2,\quad 1/2\le-\beta\gamma_3'\le3.
\]
The symbol of \(P_{j,u,t}\) is
\(\phi_j(\beta_jt(\xi-\gamma_j(u))-b_j)\), where
\((b_1,b_2,b_3)=(\sigma,0,-\beta\sigma)\) and the smooth cutoffs \(\phi_j\) have support in \([-2\cdot10^{-5},2\cdot10^{-5}]\).
The coefficient \(|c_\nu|\le1\) is supported on \(u\in U_\nu\). The nested bounded intervals \(U_\nu\subset U_\nu^*\subset U_\nu^{**}\) have successive margins at least \(2\cdot10^5/T_{\min}\); for each \(j\), the sets
\(\gamma_j(U_\nu^{**})+[-100,100]/(\beta_jT_{\min})\) are disjoint between arcs. These are exactly the model hypotheses in \cite[Theorem 4.2]{GL}.

\begin{lemma}\label{density}
Set \(r=15/8\). Suppose \(A>0,D\ge1\), \(\norm{F_j}_2\le D\sqrt A\), and at almost every \(x\) at most one \(M_rF_j(x)\) exceeds \(D\). Then
\[
 |\Lambda(F_1,F_2,F_3)|\le C D^3 A
\]
uniformly over all finite model truncations. The dependence on the first three and zeroth cutoff derivative norms is at most polynomial.
\end{lemma}

\begin{proof}
Divide all inputs by \(D\). First work with Schwartz inputs. In coordinate \(j\) the dyadic space interval \(L\) at scale \(T\) has length \(\beta_jT\). Assign \(L\) to integer \(n_j\) by
\[
 2^{n_j-1}<\inf_L M_r F_j\le2^{n_j}.
\]
For each fixed level take as initial intervals all maximal dyadic intervals where the strict lower bound holds, and denote their union by \(\Omega_j\). The maximal theorem applied at exponent \(2/r>1\) implies
\begin{equation}\label{omega}
 |\Omega_j|\le CA2^{-2n_j}.
\end{equation}
Maximal intervals exist since a qualifying interval is in the level set of finite measure. Along a chain of decreasing dyadic intervals the infimum is nondecreasing; thus the admissible intervals at a given level occur consecutively. In a finite model discard initial intervals shorter than the smallest relevant spatial length; the remainder is finite by \eqref{omega}. The common restriction to the three levels is constant on intervals of length \(\beta T\), because all three interval partitions are nested; along each spatial chain it is the intersection of consecutive scale ranges, hence consecutive. This verifies the spatial hypotheses of \cite[Lemma 9.1 and first paragraph of Section 10]{GL}.

For coordinate \(j\), use \cite[Lemma 8.1]{GL} with \(d=7/4<r\), \(q=5/2>d'=7/3\), and initial bound \(B_0=2^{n_j}\). At covering level \(m_j\ge0\), let \(\Xi_j=2^{q m_j}\). Their selection with thresholds proportional to \(2^{n_j-m_j}\) gives tree tops of Carleson constant \(O(\Xi_j)\) on every initial interval, with multiplicity. The first-cover levels partition the contributing indices; uncovered indices after all levels have zero contribution, as in their Section 9. By \cite[Lemma 9.1, (9.2)]{GL}, taking \(v=40\), the nonnegative functions \(W_j\) controlling the selected-level Peetre maximal functions, square functions and partial-sum estimates satisfy
\begin{equation}\label{W}
 \norm{W_j}_v\le C2^{n_j-m_j}(\Xi_j|\Omega_j|)^{1/v}.
\end{equation}
The sum over disjoint initial intervals has exactly the indicated \(L^v\) bound. In particular these controls are independent of arc and top frequency.

Fix all \(n_j,m_j\). Choose one coordinate \(i\), enumerate its selected trees through level \(m_i\), and assign the indices to the first tree covering them. In \cite[Section 10, (10.1)]{GL}, their single-tree estimate applies just with these covering functions and the common spatial restriction verified above. If \(I_{\mathcal T}\) is a top, the absolute pairing assigned to that tree is bounded by
\[
 C\int_{\widetilde\Omega\cap I_{\mathcal T}}
 W_1W_2W_3(1+N_{\mathcal T}),\qquad
 \norm{N_{\mathcal T}}_{L^{2v}(I_{\mathcal T})}
 \le C_v|I_{\mathcal T}|^{1/(2v)},\quad
 \widetilde\Omega=\bigcap_j\Omega_j .
\]
Thus in any coordinate \(i\) the total is bounded by \(C\int_{\widetilde\Omega} W_1W_2W_3Y_i\), where
\[
 Y_i=\sum_{\mathcal T}1_{I_{\mathcal T}}(1+N_{\mathcal T}),\qquad
 Z_i=\sum_{\mathcal T}1_{I_{\mathcal T}}.
\]
The dyadic Carleson moment lemma \cite[Lemma 5.1]{GL} gives
\(\norm{Z_i}_v\le C_v\Xi_i|\Omega_i|^{1/v}\).
Writing \(p'=p/(p-1)\) for the conjugate exponent, take \(q_0=(2v)'<v'\). Then Hölder on each top gives
\(\int wY_i\le C_v\int Z_i M_{q_0}w\) for nonnegative \(w\): the local integral over a top is bounded by \(C_v|I_{\mathcal T}|\inf_{I_{\mathcal T}}M_{q_0}w\).
The maximal theorem at \(v'/q_0>1\) and duality yield the same \(L^v\) bound for \(Y_i\).
Taking the least \(\Xi_i\) of the three covers and applying Hölder to the four functions yields the bound
\begin{equation}\label{levels}
 C|\widetilde\Omega|^{1-4/v}(\max_j|\Omega_j|)^{1/v}
     \min_i\Xi_i\prod_j2^{n_j-m_j}(\Xi_j|\Omega_j|)^{1/v}.
\end{equation}
Use \(\min_i\Xi_i\le(\prod_j\Xi_j)^{1/3}\).
The resulting exponent of each \(m_j\) is \(-1+q(1/3+1/v)=-5/48\), so summing all \(m_j\) is geometric. Write \(n_*=\max_j n_j\) and \(n^*=\min_j n_j\). Inserting \eqref{omega}, and \(|\widetilde\Omega|\le\min_j|\Omega_j|\), the remaining bound is
\begin{equation}\label{levels2}
 CA 2^{(1-2/v)\sum_j n_j-(2/v)n^*-2(1-4/v)n_*}.
\end{equation}
If two levels exceed zero then \(|\widetilde\Omega|=0\), by the hypothesis of the lemma. If \(n_*>0\), the other two levels are nonpositive; the coefficient of \(n_*\) in the exponent is \(-1+6/v<0\), while the coefficients of the other two are at least \(1-4/v>0\). All such levels sum geometrically. If \(n_*\le0\), write the three levels in decreasing order as \(n_*,n_*-a,n_*-a_2\) with \(0\le a\le a_2\). The exponent becomes
\[
 n_*-(1-2/v)a-(1-4/v)a_2,
\]
which again yields a convergent sum. This gives the estimate for Schwartz inputs.

For general \(L^2\) inputs first truncate spatially and then convolve with a nonnegative smooth compactly supported approximate identity. Truncation does not increase \(M_r\); convolution changes it by at most a fixed multiplicative factor. Indeed, Jensen bounds the \(r\)-th power by convolution of \(|F_j|^r\); for intervals containing \(x\) of length exceeding the kernel radius, enlarge by that radius, and for smaller intervals use the kernel supremum and the interval of radius three times its support radius about \(x\). Both bounds are \(C M(|F_j|^r)(x)\). Thus the hypothesis holds with a fixed multiple of \(D\), and these approximants converge in \(L^2\). Each finite form is continuous on three \(L^2\) factors by Plancherel for two and the bounded frequency support estimate into \(L^\infty\) for the third, followed by integration over the finite parameter region. This permits passage to the limit.
\end{proof}

\section{Smooth and curved pieces of the disc}
We apply the exact symbol decomposition of \cite[Sections 4.1--4.4]{GL}. Work on the plane \(\xi_1+\xi_2+\xi_3=0\) and allow frequency translations and permutations. Away from the boundary smooth compactly supported multipliers have integrable inverse Fourier transform. At the six exceptional points, the boundary tangent is \(\xi_j=\text{constant}\) for one coordinate; translate the point to zero and place that coordinate first. The local graph \(\xi_1=h(\xi_2)\) has \(|h(s)|\asymp s^2\) and \(|h'(s)|\asymp|s|\). Subtraction of the tangent half-plane restricts the remaining symbol to \(|\xi_1|\lesssim|\xi_2|^2\), with \(|\xi_3|\asymp|\xi_2|\).
On each dyadic annulus \(|\xi_2|\asymp b\) use an inner cutoff where \(|\xi_1|\ll b^2\) (the curved condition is constant there), and its complement \(|\xi_1|\asymp b^2\) (the flat condition is constant on each side). The inner smooth terms may carry the fixed half-line projection in the first coordinate. All smooth terms in these annuli have uniformly bounded rescaled derivatives. We also retain the finite number of tangent half-plane terms with one-dimensional cutoffs. The arc parametrizations in the remaining curved terms, their nested intervals and finite coloring are those of \cite[Section 4.4]{GL}; in these annuli the first-coordinate width is comparable to \(b^2\), the two other widths to \(b\), and \(\beta\asymp b\). Away from exceptional points all widths and \(\beta\) are fixed.

\subsection*{Annular smooth pieces}
We first establish the endpoint bounds for the annular smooth pieces. Throughout the annular argument \(0<b\le1\). For a smooth term \(m_b\) with support
\[
 |\xi_1|\le Cb^2,\quad cb\le|\xi_2|\le Cb,\qquad
 |\partial_1^i\partial_2^k m_b|\le C_{i,k} b^{-2i-k}\quad(i+k\le4),
\]
let \(Q_b\) be a smooth annular projection equal to one on the support in both long coordinates. Put \(\kappa_s(x)=s(1+s|x|)^{-2}\). Rescaling and integrating by parts twice in each frequency variable bounds the kernel by
\(C\kappa_{b^2}\otimes\kappa_b\).
Hence the pairing over these terms is bounded by
\[
 C\sum_b\int(\kappa_{b^2}*|F_1|)(\kappa_b*|Q_bF_2|)|Q_bF_3| .
\]
If the bounded test is \(F_1\), its convolution is bounded by a constant times its supremum norm, and the remaining sum is controlled by Cauchy--Schwarz and Plancherel with finite frequency overlap. If the test is a long coordinate, interchange the last two coordinates if necessary and write \(H=F_3\). The rescaled derivative bounds persist by the chain rule (\(b^{-1}\le b^{-2}\)). Cauchy--Schwarz and Plancherel for \(Q_bF_2\) reduce the assertion to
\begin{equation}\label{carleson}
 \sum_b\int(\kappa_{b^2}*|F_1|)^2|Q_bH|^2
 \le C\norm{F_1}_2^2\norm H_\infty^2 .
\end{equation}
\begin{lemma}[Annular embedding]\label{annembed}
For the smooth annular projections just specified, every \(F_1\in L^2(\R)\) and \(H\in L^\infty(\R)\) satisfies \eqref{carleson}.
\end{lemma}
\begin{proof}
For every interval \(J\), one has
\[
 \sum_{1/b\le|J|}\int_J|Q_bH|^2\le C|J|\norm H_\infty^2.
\]
Split \(H\) into its restriction to \(3J\), controlled by Plancherel and finite frequency overlap, and the outside part, controlled pointwise on \(J\) by the annular kernel tail \(C(b|J|)^{-1}\norm H_\infty\); its squares sum geometrically. For \(|x-x'|\le1/b\), since \(b\le1\),
\[
 1+b^2|x'-y|\le1+b^2|x-y|+b^2|x-x'|
 \le2(1+b^2|x-y|).
\]
Consequently \(\kappa_{b^2}(x-y)\le4\kappa_{b^2}(x'-y)\). Convolution with this radially decreasing kernel is dominated by \(C_0M\) uniformly in \(b\), by decomposing into dyadic shells. Thus \((\kappa_{b^2}*|F_1|)(x)>s\) implies \([x-1/b,x+1/b]\subset\{MF_1>s/(4C_0)\}\). The component interval \(J\) of that open level set containing \(x\) has length at least \(1/b\). Apply the preceding interval estimate on all components and integrate in \(2s\,\dd s\); the \(L^2\) maximal theorem proves \eqref{carleson}.
\end{proof}
These strong \(L^2\times L^2\to L^1\) bounds extend to infinite annular sums by the square-function tails in at least one annular input. If a term carries the fixed half-line projection in an input coordinate, apply its \(L^2\) bound there. If it carries the projection in the test coordinate, instead move it to the output, after the strong \(L^1\) estimate. Tangent half-plane terms with smooth cutoffs have the same property. We thus obtain finitely many operators of the shape \(P\,T\), where \(T\) has strong \(L^2\times L^2\to L^1\) bound and \(P\) is a fixed half-line projection or the identity.

\subsection*{Curved pieces}
For the curved terms, the reduction \cite[(4.5)--(4.6)]{GL} may briefly be described as follows. For a boundary \(\xi_1=u_*=\gamma_2^{-1}(\xi_2)\), insert on the relevant half-side
\[
 \int_0^\infty\vartheta(\sigma t(\xi_1-u_*))\frac{\dd t}{t}=1,
 \qquad\int_0^\infty\vartheta(s)\frac{\dd s}{s}=1,
\]
with \(\vartheta\) smooth and supported near one. The parameter scales below the arc cutoff \(T_{\min}\) give smooth pieces as above. On the remaining scales insert the normalized bump \(t\rho(t(u-u_*))\) in \(u\), use the coordinates \(t(\xi_1-u)-\sigma\), \(\beta t(\xi_2-\gamma_2(u))\), and expand the rescaled smooth coefficient into Fourier modes. This produces \eqref{model}, summed over finitely many colors and rapidly decreasing Fourier coefficients, with polynomial growth of the cutoff seminorms. The graph extensions, disjointness of enlarged projections and uniform coefficient derivative estimates are precisely the geometric facts in \cite[Sections 4.1, 4.3--4.4]{GL}; the estimates on the smooth small-scale pieces also follow there.

\begin{proof}[Proof of the one-dimensional Euclidean bound in Theorem \ref{main}]
For the remainder tensor \(\mathcal R_0=f\otimes g-L\), each pair \((u,v)\) from \eqref{randomtensor}, paired with \(|H|\le1_E\), satisfies the hypotheses of Lemma \ref{density} by \eqref{separate} and \(M_r\le M_2\), after enlarging the fixed \(D\). These hypotheses are invariant under modulation and permutation. Apply that lemma for every finite curved truncation and then sum the modes; their rapid decay dominates the polynomial dependence. The result is \(CA\) for the scalar pairing and can be averaged using \eqref{randomtensor}. Truncations can be removed by dominated convergence: the integral in \(t\) of the localized \(\vartheta\) with \(\dd t/t\) is uniformly bounded, the \(u\)-bump is normalized, and the arc cutoffs have bounded overlap for each color. The reconstructed symbols are uniformly bounded with a common compact frequency support and converge off the boundary null set. The absolute trilinear Fourier product is integrable there, since the two input transforms can be multiplied in convolution using Cauchy--Schwarz, and the test transform integrated over a bounded interval. This proves a bound \(CA\) for every bounded test supported on \(E\).

In the finitely many smooth and tangent groups \(PT\), first combine \(T[\mathcal R_0]\) in \(L^1\) using \eqref{randomtensor}; it has norm \(O(A)\) by the strong bound. Apply each fixed projection \(P\) to this \(L^1\) output. The Hilbert transform weak \((1,1)\) theorem and a finite union bound give an output \(W\) with \(\norm W_{1,\infty}\le C_0 A\). The curved output \(Z\), by the scalar pairing bound, satisfies \(\int_E|Z|\le CA\). Hence
\[
 B(f,g)=B[L]+W+Z.
\]
The outputs here agree with their Fourier representations: compact frequency support allows passing to the limit for finite sums of inputs by their \(L^2\) convergence; fixed projections may alternatively be taken on compact-frequency \(L^2\) outputs. Take \(E'=E\setminus(\Omega\cup\{|W|>4C_0\})\). Since \(|\Omega|\le A/4\) and \(|\{|W|>4C_0\}|\le\|W\|_{1,\infty}/(4C_0)\le A/4\), its measure is at least \(A/2\). On \(E'\), \(\int|W|\le4C_0A\), and \eqref{near} with a test canceling the phase controls \(\int|B[L]|\). Together with the bound for \(Z\) this proves \eqref{major}.
\end{proof}

\section{Superpositions with varying radius and center}
\begin{lemma}[Simultaneous half-line bound]\label{simhalf}
If \(P_\theta\) projects onto \(\xi<\theta\), then
\begin{equation}\label{adjoint}
 \norm{\sum_j P_{\theta_j}u_j}_{1,\infty}\le C\sum_j\norm{u_j}_1
\end{equation}
for any finite family.
\end{lemma}
\begin{proof}
This is the adjoint Carleson weak \((1,1)\) inequality (cf.\ \cite{MTT}). Take \(u_j\in L^1\cap L^2\), and perform a dyadic Calderón--Zygmund decomposition of \(\sum_j|u_j|\) at height \(s>0\). On each maximal bad interval \(I\) replace \(u_j(z)\) by
\[
 a_j(z)=e^{2\pi i\theta_j z}\frac1{|I|}
             \int_I e^{-2\pi i\theta_j y}u_j(y)\dd y,
\]
and leave it unchanged outside the bad set. Then \(\sum|a_j|\le2s\) a.e.\ and its integral is at most \(\sum\norm{u_j}_1\). The strong \(L^2\) Carleson--Hunt theorem, by duality, gives
\[
 \norm{\sum_jP_{\theta_j}a_j}_2
 \le C\norm{\sum_j|a_j|}_2\le C(s\sum_j\norm{u_j}_1)^{1/2}.
\]
Each residual has zero mean after demodulation on \(I\). Outside \(3I\), subtract the Hilbert kernel at the center and bound it by \(C|I|/|x-c_I|^2\). Integration outside all \(3I\) bounds the summed residual \(L^1\) norm by \(C\sum\norm{u_j}_1\). Since the union of \(3I\) has measure at most \(3s^{-1}\sum\norm{u_j}_1\), the distribution at height a fixed multiple of \(s\) proves \eqref{adjoint}. Extend by \(L^1\) density and the individual weak \((1,1)\) bound for each projection. The opposite projection is obtained by subtracting from the identity.
\end{proof}
\begin{proof}[Proof of the superposition bound in Theorem \ref{extensions}]

For a finite superposition of discs normalize the sum of the absolute coefficients to one. The normalization in the proof of \eqref{major}, its bad intervals and randomization are kept the same for every disc. Translating its center to zero modulates the factors, keeping the absolute values and the graph estimates unchanged; dilation to unit radius changes \(A\) to \(rA\) in the scaled variable and the scalar integral back by \(1/r\). The smooth caps and graph estimates have the same uniform constants (the graph slopes do not change after uniform dilation). Thus the neighboring and curved parts retain their scalar bounds after summing with the coefficients. For the smooth parts, the strong \(L^1\) estimates before outer projections also remain uniform. Returning to the original coordinate may vary the half-line endpoints but does not change their directions; apply \eqref{adjoint} once to the entire collection, with coefficients placed inside \(u_j\). Identity contributions are directly bounded in \(L^1\). The good-subset argument is unchanged.

For a finite complex measure \(\mu\), approximate it on compact parameter regions by masses of a partition placed at representative points, then exhaust the parameter space. Fubini shows that for almost every \((\xi,\eta)\) the set of parameters placing that point on a circular boundary has \(|\mu|\)-measure zero. For such points, along a sequence of partitions with mesh tending to zero the indicators converge for almost every parameter, so the approximating symbols converge and remain bounded by \(\norm\mu_{\rm TV}\). For Schwartz inputs dominated convergence in the Fourier integral and lower semicontinuity of the distribution bound prove Theorem \ref{extensions}; approximation in \(L^2\) gives the extension by bilinearity and the weak quasi-triangle inequality. This includes bounded-variation radial profiles, by representing the profile as a constant plus the tails of a finite signed or complex Stieltjes measure, up to countably many jump circles.
\end{proof}

\begin{remark}
For a single fixed operator, a related summation bound follows directly from randomization. For any \emph{fixed} weak \((2,2,1)\) bilinear operator \(T\) is
\[
 \norm{\sum_j T(f_j,g_j)}_{1,\infty}
 \le C'\sum_j\norm{f_j}_2\norm{g_j}_2.
\]
Balance each pair by reciprocal rescaling so that both norms equal their geometric mean. If \(\epsilon_j\) are independent fair signs, \(Y=T(\sum_j\epsilon_j f_j,\sum_j\epsilon_j g_j)\) has expectation equal to the desired sum. At each point \(Y\) has degree at most two in the signs. The inequality
\(\norm Y_{L^4_\epsilon}\le C\norm Y_{L^2_\epsilon}\) follows for real multilinear sign polynomials from writing \(P=U+\epsilon V\), expanding the fourth moment and obtaining
\(\norm P_4^2\le\norm U_4^2+3\norm V_4^2\). Induction yields \(\norm P_4^2\le\sum_S3^{|S|}|c_S|^2\), and real and imaginary parts give the complex version. Paley--Zygmund then yields \(|Y|\ge|\E Y|/2\) with fixed positive probability. Integrate this statement on each fixed level set, apply the weak bound for each sample, and use Cauchy--Schwarz in the signs and orthogonality to obtain the asserted sum.
\end{remark}

\section{A common level set for moving packets}
Now suppose \(n\ge2\). We construct a family in time \(t\) and one transverse coordinate \(y\).
For integer \(m\ge2\) put \(N=2^m\), \(K=4N\), \(\delta=2^{-K}\). For all \(K\)-digit binary strings \(a\) set
\[
 x_a=\sum_{i=1}^K a_i2^{-i},\qquad
 v_a=\sum_{i=1}^K a_i2^{-i}/i,\qquad X_a(t)=x_a-tv_a.
\]
Fix a nonzero real \(0\le\varphi\le1\) in \(C_c^\infty(-1/8,1/8)\), and
\[
 \rho(t,y)=\sum_a\varphi((y-X_a(t))/\delta)^2.
\]
The weights \(2^{-i}/i\) concentrate packets with common prefixes at time \(t\), giving a short transverse support and large common density. The following proposition combines that concentration with a second-moment estimate.
\begin{proposition}[Common packet level set]\label{packets}
On each dyadic time segment \([T,2T)\), \(T=1,2,\ldots,N/2\) restricted to powers of two,
\begin{equation}\label{rho}
 |\{(t,y):T\le t<2T,\ \rho(t,y)\ge c_0t\}|\ge c_1,
\end{equation}
where \(c_0,c_1>0\) do not depend on \(m,T\). For every family of measurable phases there is a single choice of signs satisfying \eqref{signs}.
\end{proposition}
\begin{proof}
The \(x_a\) increase in lexicographic order, with spacing \(\delta\), and the same ordering is strict for the \(v_a\), since the first differing bit has coefficient \(2^{-k}/k\) exceeding the tail sum. In particular on \([-2,-1]\) the packet supports are disjoint and contained in a fixed bounded interval.

For \(1\le t<N\) set \(j_0=\lfloor t\rfloor\). Fixing the first \(j_0\) digits, the diameter of the remaining packet centers is at most
\[
 \sum_{i>j_0}2^{-i}(1-t/i)
 \le 2^{-j_0}j_0^{-1}\sum_{j\ge1}j2^{-j}.
\]
There are \(2^{j_0}\) prefixes and \(2^{j_0}\delta\lesssim1/t\), so the support length of \(\rho(t,\cdot)\) is \(O(1/t)\). Its area in every segment \([T,2T)\) is \(O(1)\), while \(\int\rho(t,y)\dd y=\int\varphi^2=c_\varphi>0\).

We also need
\begin{equation}\label{rho2}
 \int_T^{2T}\int\rho^2\dd y\dd t\le CT^2 .
\end{equation}
The diagonal terms contribute \(O(T)\). For \(x_b>x_a\), write \(\Delta=x_b-x_a=s\delta\), \(u=v_b-v_a>0\). Packet overlap requires \(|\Delta-tu|\le\delta/4\), hence \(u\ge c \Delta/T\). The time interval of overlap has length at most \(CT\delta/\Delta\), and the spatial overlap length is at most \(\delta\). This pair contributes \(CT\delta/s\). Classify pairs by first differing bit \(k\). For each \(s\), in each of \(2^{k-1}\) parent intervals, at most \(s\) starting points cross the midpoint at distance \(s\delta\); hence at most \(2^{k-1}s\) pairs occur. Since both points lie in one parent interval of length \(2^{1-k}\), we have \(s\le2^{1-k}/\delta\); hence, summing over \(s\) costs at most \(CT\) per \(k\), and all \(k\le4T\) cost \(CT^2\). For \(k>4T\), comparison of the remaining coefficients with \(2^{-i}/k\) gives
\[
 |u-\Delta/k|\le\sum_{j=1}^{K-k}2^{-k-j}\frac{j}{k(k+j)}
 \le C2^{-k}k^{-2}.
\]
Overlap then forces
\[
 \Delta\le\delta/4+(2T/k)\Delta+CT2^{-k}k^{-2},\qquad
 s\le C(1+T2^{-k}/(\delta k^2)).
\]
Using the same pair count, the contribution from this range is
\[
 CT\sum_{4T<k\le K}(\delta2^k+T/k^2)
 \le CT(2\delta2^K+T/(4T))\le C'T,
\]
using \(\delta2^K=1\) and the integral bound for the reciprocal-square series.
This proves \eqref{rho2}. The mass in the segment is \(c_\varphi T\); by the area bound choosing \(c_0\) sufficiently small leaves at least half this mass where \(\rho\ge c_0t\). Cauchy--Schwarz and \eqref{rho2} give \eqref{rho}.

For any measurable phases \(\theta_a(t,y)\), there is one choice of signs \(\epsilon_a=\pm1\) such that
\begin{equation}\label{signs}
 \left|\left\{(t,y)\in[1,N)\times\R:
 \left|\sum_a\epsilon_a e^{i\theta_a(t,y)}
       \varphi((y-X_a(t))/\delta)\right|^2\ge c_0t/2\right\}\right|
 \ge cm .
\end{equation}
For independent fair signs put \(z_a=e^{i\theta_a}\varphi((y-X_a(t))/\delta)\) and \(S=\sum_a\epsilon_a z_a\). Then \(\E|S|^2=\rho=\sum_a|z_a|^2\). The expansion of \(S^2\overline S^2\) retains exactly the tuples with even multiplicities, giving
\[
 \E|S|^4=\sum_a|z_a|^4+2\sum_{a\ne b}|z_a|^2|z_b|^2+
 \sum_{a\ne b}z_a^2\overline z_b^2\le3\rho^2.
\]
The last sum is real by pairing opposite orders, and its absolute value is bounded by \(\sum_{a\ne b}|z_a|^2|z_b|^2\). Paley--Zygmund gives probability at least \(1/12\) of squared modulus at least \(\rho/2\). Integrate this probability on the union of the \(m\) sets in \eqref{rho}, then select a single sample; this yields \eqref{signs} with one common choice of signs.
\end{proof}

\section{The actual ball and its finite-radius error}
Write \(z=(t,x)\in\R\times\R^{n-1}\), \(d=n-1\), and let \(e\) be the first transverse unit vector. Fix nonzero real \(h\in C_c^\infty(-2,-1)\), and put \(\psi_\delta(y)=\varphi(y_1/\delta)\chi(y')\), with \(\chi\) smooth compactly supported, \(|\chi|\le1\) and equal to one on a unit cube (with \(\chi(y')\) omitted when \(n=2\)). Set
\[
 \lambda=\delta^{-12},\quad c=\lambda^3/2,\quad R=\sqrt2 c,
\]
\[
 V(t,y)=\sum_a\epsilon_a
 e^{2\pi i(-\lambda v_a^2t/4-\lambda v_a y_1/2)}
 \psi_\delta(y-x_a e+t v_a e),\qquad
 f(t,x)=e^{2\pi i ct}h(t)V(t,\lambda x).
\]
By negative-time separation, \(f\) is uniformly bounded and supported in a box \(Q_0\) of time length one and transverse side lengths \(O(\lambda^{-1})\). In particular \(\norm f_2^2\le C\lambda^{-d}\).

\begin{proposition}[Finite-radius packet estimate]\label{finitepacket}
There are signs such that the input \(f\) above satisfies \eqref{high}, with constants depending only on the fixed profiles and the dimension, for sufficiently large \(m\).
\end{proposition}
\begin{proof}
For the \(a\)-th packet, use coordinates \((r,\zeta)\) on the input frequency:
\[
 \xi=\lambda(\zeta-\lambda v_a e/2),\quad
 \xi_0=c+\beta,\qquad \beta=r+v_a\zeta_1-\lambda v_a^2/4 .
\]
Fourier transformation of \(h(t)\psi_\delta(\lambda x-x_a e+t v_a e)\) with its displayed phase gives, times the frequency volume element,
\(\epsilon_a\widehat h(r)\widehat\psi_\delta(\zeta)e^{-2\pi i x_a\zeta_1}\dd r\dd\zeta\);
the dilation Jacobian cancels. Direct expansion, using \(2c=\lambda^3\), gives
\[
 \frac{(c+\beta)^2+|\lambda(\zeta-\lambda v_a e/2)|^2-c^2}{\lambda^3}
 =r+\lambda^{-1}|\zeta|^2+\lambda^{-3}\beta^2.
\]
For the second packet let \((s,\eta,\gamma)\) be the same variables with index \(b\). The true ball condition is therefore
\begin{equation}\label{actual}
 r+s+\lambda^{-1}(|\zeta|^2+|\eta|^2)
       +\lambda^{-3}(\beta^2+\gamma^2)<0.
\end{equation}
Replacing \eqref{actual} with \(r+s<0\) yields exactly the output
\begin{equation}\label{ideal}
 e^{4\pi i ct}P_-(h^2)(t)V(t,\lambda x)^2 .
\end{equation}
Here \(P_-\) is the negative half-line Fourier projection in time: the convolution of the two \(\widehat h\) factors at frequency \(r+s\) is \(\widehat{h^2}\), while all transverse packet factors invert independently. For \(t\ge1\) and \(s\) in the support of \(h\), one has \(2<t-s\le3t\). Abel regularization, followed by Fubini for \(\varepsilon>0\), gives
\[
 \begin{aligned}
 P_-(h^2)(t)
 &=\lim_{\varepsilon\downarrow0}\int h(s)^2
 \int_{-\infty}^0 e^{2\pi(\varepsilon+i(t-s))r}\dd r\dd s\\
 &=\frac1{2\pi i}\int\frac{h(s)^2}{t-s}\dd s.
 \end{aligned}
\]
The first limit agrees with Fourier inversion by the Schwartz decay of \(\widehat{h^2}\); the last follows from dominated convergence since \(t-s>2\). Hence
\[
 |P_-(h^2)(t)|\ge\frac{\|h\|_2^2}{6\pi t}.
\]

On the box \(|r|,|s|,|\zeta|,|\eta|\le\delta^{-2}\), the additional terms in \eqref{actual} are \(O(\delta^8)\). Indeed \(\lambda^{-1}\delta^{-4}=\delta^8\), and \(|\beta|+|\gamma|\le C(\delta^{-2}+\lambda)\) makes the last term \(O(\lambda^{-1})\). A discrepancy of the conditions thus lies in \(|r+s|\le C\delta^8\). Use the \(L^\infty\) bound of one \(\widehat h\), its companion's \(L^1\) bound and the uniform \(L^1\) bound of \(\widehat\psi_\delta\). The absolute error per pair is \(O(\delta^8)\). Outside the box, the two indicator functions differ by at most one. Write
\[
 \widehat\psi_\delta(\zeta)=\delta\widehat\varphi(\delta\zeta_1)\widehat\chi(\zeta').
\]
Its \(L^1\) norm is independent of \(\delta\). The exterior is contained in the union of the tails in \(r,s,\zeta_1,\eta_1,\zeta',\eta'\), each with threshold a fixed dimensional multiple of \(\delta^{-2}\). For example,
\[
 \int_{|\zeta_1|>c\delta^{-2}}\delta|\widehat\varphi(\delta\zeta_1)|\dd\zeta_1
 =\int_{|w|>c\delta^{-1}}|\widehat\varphi(w)|\dd w=O_L(\delta^{L-1}).
\]
The \(r,s\) tails have order \(O_L(\delta^{2(L-1)})\) and the transverse vector tails order \(O_{L,n}(\delta^{2(L-d+1)})\) by integration of Schwartz decay. The other variables are bounded by their uniform \(L^1\) norms; choose fixed \(L>d+9\). Thus the exterior contributes \(O_n(\delta^8)\) per pair. Thus all \(\delta^{-2}\) pairs together give the uniform estimate
\begin{equation}\label{error}
 |B_R(f,f)(t,x)-e^{4\pi i ct}P_-(h^2)(t)V(t,\lambda x)^2|
 \le C_n\delta^6.
\end{equation}
The constants may depend on the fixed profiles. Apply \eqref{signs} with the phases in \(V\), restricting the remaining transverse coordinates to the cube where \(\chi=1\). There is a set of volume at least \(cm\lambda^{-d}\) on which \(1\le t<N\) and \(|V(t,\lambda x)|^2\ge c_0t/2\). By \eqref{ideal} and \eqref{error}, for all sufficiently large \(m\) its output modulus exceeds an absolute \(\alpha>0\) (depending only on the profiles). Hence
\begin{equation}\label{high}
 |\{|B_R(f,f)|>\alpha\}|\ge cm\lambda^{-d}.
\end{equation}
\end{proof}
\begin{proof}[Higher-dimensional Euclidean bound in Theorem \ref{main}]
This produces unbounded weak constants on smooth compactly supported inputs. Dilation preserves the ratio: \(g(z)=f(z/R)\) gives \(B_1(g,g)(z)=B_R(f,f)(z/R)\), and both measure and squared \(L^2\) norm are multiplied by \(R^n\).

To obtain the same characteristic function in both slots, divide \(f\) by a fixed bound for its modulus, write it as a sum of four nonnegative functions with values at most one and coefficients \(1,-1,i,-i\), and use symmetry and
\[
 2B_R(u,v)=4B_R((u+v)/2,(u+v)/2)-B_R(u,u)-B_R(v,v).
\]
The right side of the resulting diagonal decomposition contains only a bounded number of terms with bounded coefficients; the union bound on \eqref{high} ensures one nonnegative \(0\le u\le1\), supported in the same input box, has a fixed-height level set of the same order. Divide the input box into cubes of mesh \(\varepsilon\) and choose in each cube a measurable subset with volume equal to the integral of \(u\) there. Let \(E\) be their union. Subtracting the constant exponential at the cube center yields
\[
 \sup_{|\xi|\le R}|\widehat{1_E}(\xi)-\widehat u(\xi)|
 \le C_n R\varepsilon\,|Q_0|.
\]
For each fixed finite \(R\), insertion into the compact frequency integral gives uniform convergence of \(B_R(1_E,1_E)\) to \(B_R(u,u)\). Choose \(\varepsilon\) sufficiently small to retain the level set at half its height. Since \(|E|\le C\lambda^{-d}\), the ratio grows at least as \(cm\); scaling proves the Euclidean negative assertion of Theorem \ref{main}. \end{proof}
\begin{remark}
For any conjugate exponents \(p_1,p_2\), the product \(\|1_E\|_{p_1}\|1_E\|_{p_2}=|E|\); thus the same diagonal test excludes restricted weak-type \((p_1,p_2,1)\) bounds in higher dimensions.
\end{remark}

\section{Periodic sums and thin transitions}
\subsection*{Circular partial sums in dimension one}
\begin{proof}[Proof of the circular bound in Theorem \ref{main}]
In dimension one take trigonometric polynomials \(F,G\) on \(\TT\). For a fixed radius, move it slightly inward or outward as required by the open or closed convention so the selected lattice pairs are unchanged and no lattice pair is on the boundary. Choose a Schwartz function \(\psi\) with compact frequency support and \(|\psi|\ge c>0\) on \([-1,1]\), and multiply both periodic inputs by \(\psi(x/L)\). For sufficiently large integer \(L\) each frequency packet pair is entirely inside or outside the disc in accordance with its central lattice pair; the output is exactly \(\psi(x/L)^2 S_R(F,G)(x)\). By dividing the line into unit intervals and summing the rapidly decaying cutoff bounds,
\[
 \norm{\psi(\cdot/L)F}_2^2\le C L\norm F_{L^2(\TT)}^2,
\]
and similarly for \(G\). On \([-L,L]\) the cutoff modulus is uniformly bounded below, and the periodic output's distribution measure there is \(2L\) times its torus distribution measure. The one-dimensional Euclidean conclusion thus gives the torus bound with a uniform constant. Trigonometric polynomials are dense in \(L^2\) and each fixed partial sum is a finite continuous Fourier polynomial, so the conclusion holds for general inputs.
\end{proof}
\subsection*{Spherical partial sums in higher dimensions}
\begin{proof}[Proof of the spherical lower bound in Theorem \ref{main}]

For \(n\ge2\) preserve the exact scales of Sections 7 and 8:
\[
 R_m=2^{144\cdot2^m}/\sqrt2,\qquad
 \lambda_m=2^{48\cdot2^m}.
\]
Given any sufficiently large real radius \(\mathcal R\), take the largest \(m\) with \(R_m^{2n+4}\le \mathcal R\), and \(L=\mathcal R/R_m\ge R_m^{2n+3}\); then \(m=\log_2\log \mathcal R+O_n(1)\). Periodize the constructed smooth \(f\) with period box \(L\) and rescale to the unit torus:
\[
 F(z)=\sum_{j\in\Z^n} f(Lz+Lj).
\]
Its box does not overlap under periodization, and
\[
 \widehat F(k)=L^{-n}\widehat f(k/L),\qquad
 \norm F_\infty\le C,\quad
 |\operatorname{supp}F|\le C L^{-n}\lambda_m^{-d}.
\]
At \(z=w/L\), \(S_{\mathcal R}(F,F)(z)\) is the Riemann sum for \(B_{R_m}(f,f)(w)\) of mesh \(1/L\) in \(2n\) frequency variables. The receiving region used in \eqref{high} has \(|w|\le C_nN\) (its transverse coordinate is bounded before rescaling by \(C_nN\)). The input moment bound \(\norm f_1+\norm{|x|f(x)}_1\le C_n\) controls the Fourier density and first derivatives; the exponential adds at most \(C_n(1+N)\) to the derivative bound on the receiving region. The error from cubes entirely inside the ball is at most
\(C_n(1+N)R_m^{2n}/L\); cubes meeting its boundary lie within a shell of thickness \(C_n/L\), of volume at most \(C_nR_m^{2n-1}/L\). The same shell bound controls the difference between the strict and nonstrict ball conventions. Both errors tend to zero because \(L\ge R_m^{2n+3}\). The receiving region embeds in a period box and the fixed-height set in \eqref{high} therefore has torus measure at least
\(cmL^{-n}\lambda_m^{-d}\) after a small reduction of height. The uniformly bounded \(F\) admits the same finite polarization into nonnegative functions supported in its input box. For each fixed radius there are only finitely many lattice pairs; cube-volume matching with sufficiently small mesh approximates all the required Fourier coefficients, and hence the output uniformly. The set denominator is at most \(CL^{-n}\lambda_m^{-d}\), giving the claimed \(c_n\log\log \mathcal R\) lower bound for every sufficiently large \(\mathcal R\).
\end{proof}
\subsection*{Thin-transition approximations}
\begin{proof}[Proof of the thin-transition bound in Theorem \ref{extensions}]

Finally let \(a_\tau\) satisfy the assumptions of Theorem \ref{extensions}. Take the largest \(m\) with \(\tau\le\delta_m^{44}\), \(\delta_m=2^{-4\cdot2^m}\), so again \(m=\log_2\log(1/\tau)+O(1)\). Use the symbol \(a_\tau(\cdot/R_m,\cdot/R_m)\) in the high-dimensional packet construction. In the exact frequency variables of \eqref{actual}, a departure from the ball indicator can only occur where the modulus of the left side of \eqref{actual} is at most
\[
 M\tau R_m^2/\lambda_m^3
 =M\tau\lambda_m^3/2\le M\delta_m^8/2.
\]
Thus on the same core box the departure from the ideal half-line is restricted to \(|r+s|\le C_M\delta_m^8\), and outside it the symbol remains uniformly bounded. The proof of \eqref{error} holds with constants allowed to depend on \(M\). The same common-level-set lower bound follows. Replace the symbol by \(\widetilde a_\tau(\xi,\eta)=(a_\tau(\xi,\eta)+a_\tau(\eta,\xi))/2\). Diagonal outputs are unchanged by exchange of variables. Since \(Q\) is symmetric, the symmetrized symbol still has modulus at most \(M\) and agrees with the ball indicator whenever \(|1-Q|>M\tau\). Polarization and cube-volume matching apply since the scaled symbol is bounded and compactly supported, and dilation preserves the ratio of weak norm to measure. This proves the second assertion of Theorem \ref{extensions}.
\end{proof}

\section*{AI assistance and author responsibility}
OpenAI ChatGPT assisted with mathematical reasoning, proof development, manuscript preparation, bibliographic searches, revision, and \LaTeX{} typesetting. The authors take full responsibility for the content of this paper.


\begin{thebibliography}{9}
\bibitem{GL} L. Grafakos and X. Li, \emph{On the bilinear ball multiplier}, arXiv:2612.39957v1, 2026.
\bibitem{LT} M. Lacey and C. Thiele, A proof of boundedness of the Carleson operator, \emph{Math. Res. Lett.} \textbf{7} (2000), 361--370.
\bibitem{MTT} C. Muscalu, T. Tao and C. Thiele, \emph{The bi-Carleson operator}, Geom. Funct. Anal. \textbf{16} (2006), no.~1, 230--277.
\end{thebibliography}
\end{document}